\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage[margin=1.15in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Om}{\Omega}
\newcommand{\N}{\mathcal{N}_5}
\newcommand{\ka}{\kappa}
\newcommand{\kA}{\kappa_A}
\newcommand{\kB}{\kappa_B}
\newcommand{\kO}{\kappa_O}
\newcommand{\kC}{\kappa_C}
\newcommand{\kD}{\kappa_D}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\Log}{Log}

\newcommand{\RepoURL}{https://github.com/lixiviant-ai/telek-feliu-counterexample}

\title[A 5-Reaction Counterexample]{A 5-Reaction Counterexample to the\\ Telek--Feliu Contractibility Conjecture}
\hypersetup{pdftitle={A 5-Reaction Counterexample to the Telek\textendash Feliu Contractibility Conjecture},pdfauthor={}}
\thanks{Lean package: \href{\RepoURL}{\nolinkurl{github.com/lixiviant-ai/telek-feliu-counterexample}}.}
\thanks{Palomar proof: \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000020&version=1}{PALOMAR-2026-12-06-000020, version 1}.}

\begin{document}

\begin{abstract}
Telek and Feliu proved that the parameter region of multistationarity of a
dissipative mass-action network without relevant boundary steady states is path
connected whenever the support of its critical polynomial admits a strict
separating hyperplane, and they conjectured that the region is then
contractible. We give a counterexample: a conservative network with three
species, five reactions and stoichiometric rank one which satisfies all of
these hypotheses and whose multistationarity region is not simply connected.
The proof is elementary. It exhibits an explicit polygonal loop of
multistationary parameters and a continuous map to the punctured plane that
has winding number one along it. In the example, exponents of both signs lie
on the separating hyperplane, and the convex hulls of the positive and
negative supports meet. The hypotheses and the failure of contractibility are
formalised in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Setting}
A \emph{reaction network} on species $X_1,\dots,X_n$ consists of reactions
$\sum_i a_{ji}X_i\to\sum_i b_{ji}X_i$, $j=1,\dots,r$, with $a_j,b_j\in\mathbb{Z}_{\ge0}^n$.
Its stoichiometric matrix $N\in\mathbb{Z}^{n\times r}$ has columns $b_j-a_j$, and
under mass-action kinetics the concentrations evolve by
\begin{equation}\label{eq:ode}
  \dot x=N\,v(\ka,x),\qquad v_j(\ka,x)=\ka_j\prod_{i=1}^n x_i^{a_{ji}},\qquad \ka\in\R^r_{>0}.
\end{equation}
Let $s=\rk N$ and let $W\in\R^{(n-s)\times n}$ be a row reduced matrix of full
rank with $WN=0$. Trajectories stay in the \emph{stoichiometric compatibility
classes} $\mathcal P_c=\{x\in\R^n_{\ge0}:Wx=c\}$. The network is
\emph{conservative} if some $w\in\R^n_{>0}$ satisfies $w^{\top}N=0$; the classes
are then compact and the network is dissipative. A steady state
$x\in\partial\R^n_{\ge0}$ is a \emph{relevant boundary steady state} if its class
$\mathcal P_{Wx}$ meets $\R^n_{>0}$. Following Telek and Feliu~\cite{TF23}, the
\emph{parameter region of multistationarity} is
\[
  \Om=\bigl\{(\ka,c)\in\R^r_{>0}\times\R^{n-s}\;:\;
  \#\{x\in\R^n_{>0}: N v(\ka,x)=0,\ Wx=c\}\ge 2\bigr\},
\]
with the topology induced from $\R^r\times\R^{n-s}$. Since $c=Wx$ for a
positive $x$ at every point of $\Om$, nothing changes if the second factor is
replaced by $W(\R^n_{>0})$.

Positive steady states are parametrised by convex parameters
\cite{CFMW17,TF23}: if the columns of $E\in\R^{r\times m}_{\ge 0}$ are the
extreme rays of $\ker N\cap\R^r_{\ge0}$, then every steady-state flux is
$E\lambda$ with $\lambda\in\R^m_{>0}$, and with $h=(1/x_1,\dots,1/x_n)$ the Jacobian of
\eqref{eq:ode} is $N\operatorname{diag}(E\lambda)A^{\top}\operatorname{diag}(h)$,
where $A=(a_{ji})^{\top}$ is the reactant matrix. Let $M(h,\lambda)$ be this
matrix with rows $i_1,\dots,i_{n-s}$ replaced by the rows of $W$, where $i_k$
is the pivot of the $k$th row of $W$. The \emph{critical polynomial} is
\[
  q(h,\lambda)=(-1)^s\det M(h,\lambda)\in\R[h_1,\dots,h_n,\lambda_1,\dots,\lambda_m].
\]
Write $\sigma_+(q)$ and $\sigma_-(q)$ for the sets of exponent vectors of the
monomials of $q$ with positive and with negative coefficient. A \emph{strict
separating hyperplane} of the support of $q$ is a pair $(\omega,a)$ with
\begin{equation}\label{eq:sep}
  \omega\cdot\alpha\le a\ \ (\alpha\in\sigma_+(q)),\qquad
  \omega\cdot\beta\ge a\ \ (\beta\in\sigma_-(q)),\qquad
  \omega\cdot\beta>a\ \text{ for some }\beta\in\sigma_-(q).
\end{equation}

\subsection{The theorem and the conjecture of Telek and Feliu}
\begin{theorem}[Telek and Feliu {\cite[Theorems 2 and 3]{TF23}}]\label{th:TF}
Consider a dissipative mass-action network without relevant boundary steady
states. If the support of its critical polynomial $q$ has a strict separating
hyperplane, then $q^{-1}(\R_{<0})\cap\R^{n+m}_{>0}$ is path connected, its
closure in $\R^{n+m}_{>0}$ is $q^{-1}(\R_{\le0})\cap\R^{n+m}_{>0}$, and the
multistationarity region $\Om$ is path connected.
\end{theorem}

The first two conclusions come from the generalisation of Descartes' rule of
signs to hypersurfaces by Feliu and Telek \cite{FT22}, which shows moreover
that the negative locus $q^{-1}(\R_{<0})\cap\R^{n+m}_{>0}$ is contractible; see
also \cite{T24}. The third uses a continuous map $\Phi$ from the positive
orthant to parameter space which sends the negative locus into $\Om$ with
dense image. In the discussion of~\cite{TF23} the authors write, about
networks whose critical polynomial has a strict separating hyperplane:

\begin{quote}
``We conjecture that when this is the case, the multistationarity region is
contractible, and hence topologically very simple (for example, it has no
holes). However, this cannot be directly deduced by our arguments in the proof
of Theorem~2.''
\end{quote}

Their caution is justified. The map $\Phi$ has finite fibres whose cardinality
varies, and a path in $\Om$ need not lift to the negative locus, so
contractibility upstairs does not descend. We show that this already
happens for a network of stoichiometric rank one.

\begin{theorem}\label{th:main}
The network $\N$ of Section~\ref{sec:example} has three species and five
reactions, is conservative, has stoichiometric rank one and no relevant
boundary steady states, and the support of its critical polynomial has a
strict separating hyperplane. Its multistationarity region $\Om(\N)$ is path
connected and not simply connected. In particular it is not contractible.
\end{theorem}

Path connectedness is Theorem~\ref{th:TF}; everything else is proved by hand
in Section~\ref{sec:example} and has been checked in Lean~4
(Section~\ref{sec:lean}).

\subsection{Idea of the proof}
Because $\N$ has rank one, each compatibility class is a segment, and the
positive steady states in it are the roots of a single polynomial $f$ in one
variable. This polynomial has opposite signs at the two ends of the segment,
so a multistationary parameter has, generically, three steady states. We
single out a hypersurface $\{\pi_2=0\}$ in parameter space, the \emph{wall}, on
which $f$ can be analysed completely: a multistationary point of the wall is
of exactly one of two types, and a continuous function $\pi_1$ is positive on
the first type and negative on the second. Two consequences follow. Any path
inside the wall from a point of the first type to a point of the second must
leave $\Om$; in the slice shown in Figure~\ref{fig}(c) this is the white
island between $w_A$ and $w_B$. And $g=\pi_1+i\pi_2$ maps $\Om$ into the punctured plane.
Finally we write down a closed polygonal path in $\Om$ that crosses the wall
exactly twice, at a point $w_A$ of the first type and at a point $w_B$ of the
second. Along this path $g$ winds once around the origin, so the path cannot
be contracted in $\Om$: it encircles the island.

\section{The five-reaction counterexample}\label{sec:example}

\subsection{The network}
Let $\N$ be the network on species $K,X,Y$ with the reactions
\begin{equation}\label{eq:net}
\begin{aligned}
 A:&\ \ 2K+3X+Y\to 3K+X+2Y, &\qquad C:&\ \ K+3X+6Y\to 5X+5Y,\\
 B:&\ \ K+2X+3Y\to 2K+4Y,   &\qquad D:&\ \ K+Y\to 2X,\\
 O:&\ \ 3X\to K+X+Y.
\end{aligned}
\end{equation}
Reactions $A,B,O$ change $(K,X,Y)$ by $\nu=(1,-2,1)$ and reactions $C,D$ by
$-\nu$. Writing $K,X,Y$ also for the concentrations, \eqref{eq:ode} reads
\begin{equation}\label{eq:F}
 (\dot K,\dot X,\dot Y)=F\cdot(1,-2,1),\qquad
 F=\kA K^2X^3Y+\kB KX^2Y^3+\kO X^3-\kC KX^3Y^6-\kD KY .
\end{equation}
We take $W=\bigl(\begin{smallmatrix}1&0&-1\\0&1&2\end{smallmatrix}\bigr)$, so that
$c_1=K-Y$ and $c_2=X+2Y$, and use the class invariants
\begin{equation}\label{eq:Td}
  T=X+2K=c_2+2c_1,\qquad d=Y-K=-c_1 .
\end{equation}
Both are constant on a class. There $T$ is the largest value that $X$ can
take, so the fraction $\xi=X/T$ used below runs over $(0,1)$, and $d$ is the
excess of $Y$ over $K$, so $Y>0$ holds at every point with $K>0$ as soon as
$d\ge0$.

\begin{lemma}\label{lem:hyp}
\textup{(i)} $\rk N=1$ and $(1,1,1)N=0$; thus $\N$ is conservative.

\textup{(ii)} $\N$ has no relevant boundary steady states.

\textup{(iii)} With the six extreme rays $e_p+e_m$, $p\in\{A,B,O\}$,
$m\in\{C,D\}$, of the flux cone, the critical polynomial is
\begin{equation}\label{eq:q}
\begin{aligned}
 q={}&\lambda_{AC}(-h_K+5h_Y)+\lambda_{AD}(-h_K+6h_X)+\lambda_{BC}(-2h_X+3h_Y)\\
   &+\lambda_{BD}(4h_X-2h_Y)+\lambda_{OC}(h_K+6h_Y)+\lambda_{OD}(h_K+6h_X+h_Y).
\end{aligned}
\end{equation}
Let $\omega$ have weight $1$ on $h_K$, weight $-1$ on $\lambda_{OC}$ and
$\lambda_{OD}$, and weight $0$ on the other six variables. Then $(\omega,0)$ is
a strict separating hyperplane of the support of $q$.
\end{lemma}

\begin{proof}
(i) Every column of $N$ is $\pm\nu$, and $(1,1,1)\cdot\nu=0$.

(ii) Let $(K,X,Y)\ge0$ lie on the boundary of a class that meets the positive
orthant, so $T>0$ and $c_2=X+2Y>0$. If $X=0$ then $K>0$ and $Y>0$, and
$F=-\kD KY<0$. If $X>0$ then $K=0$ or $Y=0$, every term of $F$ other than
$\kO X^3$ vanishes, and $F>0$.

(iii) Since $Nv=0$ if and only if $v_A+v_B+v_O=v_C+v_D$, the flux cone
$\ker N\cap\R^5_{\ge0}$ is generated by the six vectors $e_p+e_m$: a nonzero
flux $v$ with $S=v_A+v_B+v_O$ equals $\sum_{p,m}(v_pv_m/S)(e_p+e_m)$. Each
$e_p+e_m$ is extreme, because a flux $u\le e_p+e_m$ vanishes outside
$\{p,m\}$ and has $u_p=u_m$.

The pivots of $W$ are $K$ and $X$, so $M$ consists of the two rows of
$W$ and the $Y$-row of the Jacobian, which is
$\sum_{p,m}\lambda_{pm}\,(a_p-a_m)\odot h$ because the $Y$-entry of $N$ is $+1$
on $A,B,O$ and $-1$ on $C,D$. As $(1,0,-1)\times(0,1,2)=\nu$, we get
$\det M=\sum_{p,m}\lambda_{pm}\sum_i\nu_i(a_{pi}-a_{mi})h_i$ and $q=-\det M$.
The six differences $a_p-a_m$ are $(1,0,-5)$, $(1,3,0)$, $(0,-1,-3)$,
$(0,2,2)$, $(-1,0,-6)$, $(-1,3,-1)$, which gives \eqref{eq:q}. The monomial
$\lambda_{pm}h_i$ has $\omega$-value $[i=K]-[p=O]$, where a bracket is $1$ if
the statement inside holds and $0$ otherwise. The nine positive
monomials have values $0,0,0,0$ (pairs $AC,AD,BC,BD$) and $0,-1,0,-1,-1$ (pairs
$OC$, $OD$); the four negative monomials $\lambda_{AC}h_K$,
$\lambda_{AD}h_K$, $\lambda_{BC}h_X$, $\lambda_{BD}h_Y$ have values $1,1,0,0$.
\end{proof}

By Theorem~\ref{th:TF}, $\Om(\N)$ is path connected. The closure property can
also be seen directly: $q$ is linear in $\lambda_{OC}$ with positive
coefficient $h_K+6h_Y$, so decreasing $\lambda_{OC}$ slightly moves any point
of $\{q\le0\}$ into $\{q<0\}$.

\subsection{Reduction to a segment}
Fix $(\ka,c)$ and suppose $\mathcal P_c$ contains a positive point. Then $T>0$
and $X=T-2K<T$, so the positive points of $\mathcal P_c$ are
\begin{equation}\label{eq:seg}
 X=T\xi,\qquad K=\tfrac T2(1-\xi),\qquad Y=d+\tfrac T2(1-\xi),\qquad 0<\xi<1,\ \ Y>0 .
\end{equation}
By \eqref{eq:F}, the positive steady states in $\mathcal P_c$ correspond to
the zeros $\xi\in(0,1)$ with $Y(\xi)>0$ of the polynomial $f(\xi)=F(\ka;K(\xi),X(\xi),Y(\xi))$.

\subsection{Two observables}
The polynomial $f$ is hard to control directly, but it splits into two pieces
that are easy to control on a suitable hypersurface of parameters. On that
hypersurface each piece, once nonnegative, stays positive as $\xi$ increases
(Lemma~\ref{lem:wall}), while the two pieces have opposite signs at every
steady state. Two steady states then force one of two incompatible sign
patterns (Proposition~\ref{prop:nonzero}).

With $K,X,Y$ as in \eqref{eq:seg}, define polynomials in $(\ka,c,\xi)$ by
\begin{align*}
 U&=2\kD\bigl(\kA KX^3+\kB X^2Y^2\bigr)-\kB T^2d^2\bigl(\kC X^3Y^5+\kD\bigr),\\
 V&=2\kD\kO X^3-\bigl(2\kD-\kB T^2d^2\bigr)KY\bigl(\kC X^3Y^5+\kD\bigr).
\end{align*}
Expanding the right-hand side gives the identity
\begin{equation}\label{eq:split}
  2\kD\,f=K\,Y\,U+V ,
\end{equation}
so $U$ and $V$ have opposite signs, or both vanish, at every zero of $f$ with
$K,Y>0$. Let
\begin{equation}\label{eq:pi}
 \pi_2=\kC T^3d^5-\kD,\qquad
 \pi_1=\max_{\xi\in[0,1]}\min(U,-V)^+-\max_{\xi\in[0,1]}\min(-U,V)^+ ,
\end{equation}
where $t^+=\max(t,0)$. Both are continuous functions of $(\ka,c)\in\R^5\times\R^2$,
the second because a maximum over a compact interval of a jointly continuous
function is continuous. The function $\pi_1$ records which of the two sign
patterns $U>0>V$ and $U<0<V$ occurs somewhere on the segment. We call
$\{\pi_2=0\}$ the \emph{wall}. At a point of
the wall with $\ka>0$ and $T>0$ we have $d>0$, hence $Y>0$ on $[0,1]$.

\begin{lemma}\label{lem:wall}
Let $\ka>0$, $T>0$, $d>0$ and $\kD=\kC T^3d^5$.

\textup{(a)} $U(0)<0$, $U(1)=0$, and if $0<\xi_1<\xi_2<1$ and $U(\xi_1)\ge0$ then $U(\xi_2)>0$.

\textup{(b)} If $0\le\xi_1<\xi_2\le1$ and $V(\xi_1)\ge0$ then $V(\xi_2)>0$.
\end{lemma}

\begin{proof}
(a) Substituting $\kD=\kC T^3d^5$ and $X=T\xi$, $K=\frac T2(1-\xi)$ gives
\[
 U=\kC T^5d^2\Bigl(\kA T^2d^3\,(1-\xi)\xi^3-\kB\,G(\xi)\Bigr),\qquad
 G(\xi)=\xi^3Y^5-2d^3\xi^2Y^2+d^5 .
\]
Thus $U(0)=-\kB\kC T^5d^7<0$ and, since $Y(1)=d$, $U(1)=0$. It remains to show
that $\psi=G/((1-\xi)\xi^3)$ is strictly decreasing on $(0,1)$. We have
$\psi'=-\xi^2E/((1-\xi)\xi^3)^2$ with $E=(3-4\xi)G-\xi(1-\xi)G'$. Using
$Y'=-T/2$ and $\xi(1-\xi)T/2=\xi(Y-d)$ one finds
\[
 E=4\xi^4Y^5-5d\,\xi^4Y^4-2d^3\xi^2Y^2+4d^4\xi^3Y+3d^5-4d^5\xi .
\]
Put $u=1-\xi>0$ and $w=\xi(Y-d)>0$. Then
\begin{align*}
 E={}&d^3\xi^2\bigl((2ud-w)^2+7w^2\bigr)
   +d^2\xi\bigl(4(ud+w)(ud-w)^2+4u^3d^3+16w^3\bigr)\\
  &+d\bigl(2u^4d^4+(u^2d^2-w^2)^2+14w^4\bigr)+4\xi^4(Y-d)^5>0,
\end{align*}
an identity of polynomials in $(\xi,Y,d)$ which is checked by expansion.

(b) Let $c_0=2\kD-\kB T^2d^2$. If $c_0\le0$ then $V>0$ for every $\xi\in(0,1]$.
If $c_0>0$ then $V(0)=-c_0\frac T2(d+\frac T2)\kD<0$, and for $\xi>0$
\[
 V/\xi^3=2\kD\kO T^3-c_0\,K\,Y\,\bigl(\kC T^3Y^5+\kD\,\xi^{-3}\bigr).
\]
On $(0,1]$ the factors $K\ge0$, $Y>0$ and $\kC T^3Y^5+\kD\xi^{-3}>0$ are
decreasing, and $Y$ and the last factor strictly so, with $K>0$ on $(0,1)$.
Hence $V/\xi^3$ is strictly increasing.
\end{proof}

\begin{proposition}\label{prop:nonzero}
The map $\pi=(\pi_1,\pi_2)$ does not vanish on $\Om(\N)$. More precisely, let
$(\ka,c)\in\Om(\N)$ lie on the wall. Then exactly one of the following holds:
$U(a)>0>V(a)$ for some $a\in[0,1]$, and then $\pi_1>0$; or $U(b)<0<V(b)$ for
some $b\in[0,1]$, and then $\pi_1<0$.
\end{proposition}

\begin{proof}
At such a point $\ka>0$, $T>0$, $d>0$, and $f$ has zeros
$\xi_1<\xi_2$ in $(0,1)$. By \eqref{eq:split}, $K\,Y\,U=-V$ at each zero, with
$KY>0$. If $U(\xi_1)\ge0$, then $U(\xi_2)>0$ by Lemma~\ref{lem:wall}(a), so
$V(\xi_2)<0$ and $a=\xi_2$ works. Otherwise $U(\xi_1)<0<V(\xi_1)$ and
$b=\xi_1$ works. Suppose both $a$ and $b$ existed. Then $0<a<1$, because
$U(0)<0$ and $U(1)=0$. If $b<a$, Lemma~\ref{lem:wall}(b) gives $V(a)>0$. If
$b>a$, then $b<1$ because $U(1)=0$, and Lemma~\ref{lem:wall}(a) gives $U(b)>0$.
Both are contradictions. So exactly one of the two maxima in
\eqref{eq:pi} is positive and the other is zero.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\scriptsize]
 \node[anchor=west,font=\footnotesize] at (-0.05,3.0) {\textbf{(a)}};
 \foreach \y/\l/\src/\tgt in {2.4/A/{2K+3X+Y}/{3K+X+2Y},
      1.85/B/{K+2X+3Y}/{2K+4Y}, 1.3/O/{3X}/{K+X+Y},
      0.45/C/{K+3X+6Y}/{5X+5Y}, -0.1/D/{K+Y}/{2X}}{
   \node[anchor=east,inner sep=1pt] at (1.6,\y) {$\src$};
   \draw[-{Stealth[length=3.5pt]}] (1.7,\y) -- node[above=-2pt,font=\tiny]{$\kappa_{\l}$} (2.4,\y);
   \node[anchor=west,inner sep=1pt] at (2.5,\y) {$\tgt$};}
 \draw (4.38,2.55) -- (4.45,2.55) -- (4.45,1.15) -- (4.38,1.15);
 \draw (4.38,0.6) -- (4.45,0.6) -- (4.45,-0.25) -- (4.38,-0.25);
 \node[anchor=west,inner sep=1pt] at (4.5,1.85) {$+\nu$};
 \node[anchor=west,inner sep=1pt] at (4.5,0.17) {$-\nu$};
 \node at (2.1,-0.75) {$\nu=(1,-2,1)$};
\end{tikzpicture}\hfill
\begin{tikzpicture}[font=\scriptsize]
 \node[anchor=west,font=\footnotesize] at (-1.0,3.0) {\textbf{(b)}};
 \foreach \y/\l in {2.4/AC,1.9/AD,1.4/BC,0.9/BD,0.4/OC,-0.1/OD}{
   \node[anchor=east,inner sep=1pt] at (-0.4,\y) {$\lambda_{\l}$};
   \draw[gray!40] (-0.3,\y) -- (3.6,\y);}
 \draw[violet,very thick] (2.0,-0.4) -- (2.0,2.7);
 \node[violet,anchor=south,inner sep=1pt] at (2.0,2.72) {$\omega\cdot\alpha=0$};
 \foreach \x/\t in {0.9/-1,2.0/0,3.1/1}{\node at (\x,-0.75) {$\t$};}
 \foreach \x/\y/\t in {3.1/2.4/h_K,3.1/1.9/h_K,2.14/1.4/h_X,2.14/0.9/h_Y}{
   \draw[thick,fill=white] (\x,\y) circle (1.8pt); \node[font=\tiny,anchor=west,inner sep=1pt] at (\x+0.08,\y) {$\t$};}
 \foreach \x/\y/\t in {1.86/2.4/h_Y,1.86/1.9/h_X,1.86/1.4/h_Y,1.86/0.9/h_X,1.86/0.4/h_K,1.86/-0.1/h_K,
      0.9/0.4/h_Y,0.9/-0.1/{h_X,\,h_Y}}{
   \fill (\x,\y) circle (1.8pt); \node[font=\tiny,anchor=east,inner sep=1pt] at (\x-0.08,\y) {$\t$};}
\end{tikzpicture}\hfill
\begin{tikzpicture}[font=\scriptsize,x=1.9cm,y=0.2cm]
 \node[anchor=west,font=\footnotesize] at (-0.55,8.5) {\textbf{(c)}};
 \begin{scope}
 \clip (-0.3,-9) rectangle (1.3,6);
 \fill[gray!28] (-0.3,-9) -- (1.075,-9) -- (1.075,5.1) -- (1.25,6) -- (0.85,6)
    -- (0.75,5.33) -- (0.683,5) -- (0.5,4.5) -- (-0.3,4.5) -- cycle;
 \fill[white] (0.065,-8.8) -- (0.055,-1.3) -- (0.07,-1) -- (0.12,0) -- (0.27,1)
    -- (0.45,2) -- (0.65,3) -- (0.85,4) -- (0.94,4.45) -- (0.917,4) -- (0.65,0)
    -- (0.45,-3) -- (0.317,-5) -- (0.183,-7) -- cycle;
 \draw[dashed,thick] plot[smooth cycle,tension=0.7] coordinates {(0,0) (-0.03,-7) (0.03,-8.95) (0.5,-5.6) (1,0) (1.03,2.5) (1.0,4.75) (0.78,4.9) (0.6,4.25) (0.3,3.8) (-0.05,2.6)};
 \draw[violet,thick] (-0.3,0) -- (1.3,0);
 \end{scope}
 \draw (-0.3,-9) rectangle (1.3,6);
 \fill (0,0) circle (1.6pt) node[above left=0pt] {$w_A$};
 \fill (1,0) circle (1.6pt) node[above right=0pt] {$w_B$};
 \node at (0.42,-2.2) {$1$};
 \node at (0.8,-5.5) {$\ge3$};
 \node at (0.1,5.25) {$1$};
 \node[violet,anchor=south west,inner sep=1.5pt] at (0.2,0.1) {$\pi_2=0$};
 \node at (0.5,-11.6) {$s$};
 \node at (-0.52,-1.5) {$t$};
 \foreach \x in {0,1}{\draw (\x,-9) -- (\x,-9.5); \node[font=\tiny] at (\x,-10.4) {$\x$};}
 \foreach \y in {-8,-4,0,4}{\draw (-0.3,\y) -- (-0.33,\y); \node[font=\tiny,anchor=east,inner sep=1pt] at (-0.34,\y) {$\y$};}
\end{tikzpicture}
\caption{\textup{(a)} The network $\N$. \textup{(b)} The thirteen monomials
$\lambda_{pm}h_i$ of the critical polynomial \eqref{eq:q}, placed by pair
$pm$ and by their value under $\omega$; filled dots have positive and open
dots negative coefficient. Dots drawn next to the line have value $0$ and lie
on the separating hyperplane. \textup{(c)} Number of positive steady states in
the class $c^*$ on the plane
$\log_{10}\ka=(1-s)\log_{10}w_A+s\log_{10}w_B+t\,e_D$, where $t$ shifts
$\log_{10}\kD$ away from the wall, computed numerically on a $97\times91$
grid; shaded: at least three, white: one. The multistationarity region
surrounds a monostationary island that crosses the wall between $w_A$ and
$w_B$. The dashed curve sketches a loop around the island in this plane; the
certified loop of Theorem~\ref{th:loop} also crosses the wall at $w_A$ and
$w_B$ but leaves the plane.}\label{fig}
\end{figure}

\subsection{A winding lemma}
\begin{lemma}\label{lem:wind}
Let $Z$ be a topological space, $g\colon Z\to\C\setminus\{0\}$ continuous, and
$z_0,z_1\in Z$ with $\im g(z_0)>0>\im g(z_1)$. Let $\gamma^+,\gamma^-$ be paths
in $Z$ from $z_0$ to $z_1$ such that $g\circ\gamma^+$ avoids $(-\infty,0]$ and
$g\circ\gamma^-$ avoids $[0,\infty)$. Then $\gamma^+$ and $\gamma^-$ are not
homotopic relative to their endpoints. In particular $Z$ is not simply
connected.
\end{lemma}

\begin{proof}
Let $\Log$ be the principal branch of the logarithm on
$\C\setminus(-\infty,0]$. The paths $L^+=\Log(g\circ\gamma^+)$ and
$L^-=\Log(-g\circ\gamma^-)+i\pi$ are continuous lifts of $g\circ\gamma^+$ and
$g\circ\gamma^-$ through $\exp\colon\C\to\C\setminus\{0\}$. Since
$\im g(z_0)>0$ we have $L^-(0)=L^+(0)$, and since $\im g(z_1)<0$ we have
$L^-(1)=L^+(1)+2\pi i$. Lifts through a covering map of two paths that are
homotopic relative to endpoints, starting at the same point, end at the same
point.
\end{proof}

\subsection{The loop}
Fix the class $c^*=(-\tfrac1{100},\tfrac{101}{50})$, that is, $T=2$ and
$d=\tfrac1{100}$, and use $K\in(0,1)$ as coordinate on it: $X=2-2K$,
$Y=K+\tfrac1{100}$. In the notation of \eqref{eq:seg} this is $K=1-\xi$. Let
$\varphi_\ka(K)=F(\ka;K,2-2K,K+\tfrac1{100})$. Then
\begin{equation}\label{eq:ends}
 \varphi_\ka(0)=8\kO>0,\qquad \varphi_\ka(1)=-\tfrac{101}{100}\kD<0,
 \qquad \ka\mapsto\varphi_\ka(K)\ \text{is linear.}
\end{equation}
For $0<K_1<K_2<1$ the set
$\mathcal V(K_1,K_2)=\{\ka\in\R^5_{>0}:\varphi_\ka(K_1)<0<\varphi_\ka(K_2)\}$ is
therefore convex, and $\mathcal V(K_1,K_2)\times\{c^*\}\subset\Om(\N)$:
by the intermediate value theorem $\varphi_\ka$ has a zero in each of
$(0,K_1)$, $(K_1,K_2)$ and $(K_2,1)$. Consider the five rate vectors
$\ka=(\kA,\kB,\kO,\kC,\kD)$
\[
\begin{array}{ll}
 v_1=(1,\,10^{-6},\,10^{-24},\,1,\,10^{-17}), & w_A=(10^{-4},\,10^{-6},\,10^{-27},\,1,\,8\cdot10^{-10}),\\
 v_2=(10^{-1},\,10^{-3},\,10^{-21},\,1,\,10^{-14}), & w_B=(10^{-4},\,10^{-1},\,10^{-18},\,1,\,8\cdot10^{-10}),\\
 u=(10^{-1},\,10^{-1},\,10^{-22},\,1,\,10^{-4}).
\end{array}
\]

\begin{table}[ht]
\centering
\begin{tabular}{c|ccccc}
 segment & $[v_1,w_A]$ & $[w_A,u]$ & $[v_1,v_2]$ & $[v_2,w_B]$ & $[w_B,u]$\\\hline
 $K_1$ & $3\cdot10^{-12}$ & $10^{-12}$ & $0.99$ & $0.7$ & $0.7$\\
 $K_2$ & $2\cdot10^{-6}$ & $10^{-4}$ & $0.999993$ & $0.9995$ & $0.95$
\end{tabular}
\caption{For each segment, both endpoints lie in $\mathcal V(K_1,K_2)$.}\label{tab:wit}
\end{table}

\begin{theorem}\label{th:loop}
Let $\gamma^+$ be the polygonal path $v_1\to w_A\to u$ and $\gamma^-$ the
polygonal path $v_1\to v_2\to w_B\to u$ in $\R^5_{>0}\times\{c^*\}$. Both lie in
$\Om(\N)$, and they are not homotopic in $\Om(\N)$ relative to their endpoints.
Hence $\Om(\N)$ is not simply connected, and not contractible.
\end{theorem}

\begin{proof}
For each of the five segments, the two endpoints lie in the convex set
$\mathcal V(K_1,K_2)$ with $K_1,K_2$ as in Table~\ref{tab:wit}; this is the
evaluation of the polynomial $\varphi_\ka$ at twenty rational points. Hence
both paths lie in $\Om(\N)$.

On the class $c^*$ we have $\pi_2=8\cdot10^{-10}\kC-\kD$, which is linear in
$\ka$, positive at $v_1,v_2$, zero at $w_A,w_B$ and negative at $u$. So
$\gamma^+$ meets the wall only at $w_A$ and $\gamma^-$ meets it only at $w_B$.
At $\xi=1-10^{-11}$, that is, $K=10^{-11}$, exact rational evaluation gives,
to three significant figures,
\begin{align*}
 \text{at }w_A:&\quad U\approx 1.28\cdot10^{-23}>0>V\approx-1.92\cdot10^{-31},\\
 \text{at }w_B:&\quad U\approx-1.95\cdot10^{-23}<0<V\approx1.92\cdot10^{-26},
\end{align*}
so $\pi_1(w_A)>0>\pi_1(w_B)$ by Proposition~\ref{prop:nonzero}. Thus
$g=\pi_1+i\pi_2$ maps $\Om(\N)$ to $\C\setminus\{0\}$, $g\circ\gamma^+$ meets
the real axis only at a positive number, and $g\circ\gamma^-$ only at a
negative number. Lemma~\ref{lem:wind} applies with $z_0=(v_1,c^*)$ and
$z_1=(u,c^*)$.
\end{proof}

\begin{remark}\label{rem:lift}
All checks in the proof are exact rational computations; the wide range of
magnitudes is what makes the two crossings of the wall land on opposite sides
of the monostationary part of the wall (Figure~\ref{fig}(c)). Heuristically,
at each point of the loop $\gamma^+\cdot\overline{\gamma^-}$ the interval
$(K_1,K_2)$ contains a steady state at which $\varphi_\ka$ changes sign from
negative to positive, and at a simple such zero $q<0$. If these steady states
could be chosen continuously around the loop, the loop would lift to the
negative locus of $q$, which is contractible \cite{FT22}, and it would be
null-homotopic in $\Om$. Theorem~\ref{th:loop} shows that no such choice
exists.
\end{remark}

\section{Concluding remarks and formal verification}\label{sec:minimal}

\begin{remark}[Both signs on the hyperplane]\label{rem:hulls}
The hyperplane $(\omega,0)$ of Lemma~\ref{lem:hyp} satisfies \eqref{eq:sep},
but six positive and two negative exponents lie on it
(Figure~\ref{fig}(b)). For $\N$ this cannot be avoided: no hyperplane has all
of $\sigma_+(q)$ strictly on one side and all of $\sigma_-(q)$ strictly on the
other, because the convex hulls of the two sets meet. Indeed, in exponent
space,
\[
 \tfrac12\bigl(\lambda_{BC}h_X+\lambda_{BD}h_Y\bigr)=\tfrac12\bigl(\lambda_{BD}h_X+\lambda_{BC}h_Y\bigr),
\]
where the two monomials on the left are negative and the two on the right
positive in \eqref{eq:q}. So the conjecture of Telek and Feliu can fail when
exponents of both signs lie on the separating hyperplane.
\end{remark}

\begin{remark}[Questions left open]
We do not determine the homotopy type of $\Om(\N)$, and we do not address its
projection to the space of rate constants. Nor do we address here whether
the conjecture holds under the stronger assumption
$\conv\sigma_+(q)\cap\conv\sigma_-(q)=\emptyset$, or whether a counterexample
exists with fewer species or fewer reactions.
\end{remark}

\subsection{Formal verification}\label{sec:lean}
The accompanying Lean~4 package \cite{Lean4,mathlib}, whose address is given
on the first page, has two entry points. The file \texttt{Challenge.lean} defines
mass-action networks, steady states and the set
$\Om\subset\R^r\times\R^{n-s}$ literally as in Section~1, and states twelve
theorems about $\N$. Eleven of them make up Lemma~\ref{lem:hyp} and its
consequences: the rank, the conservation laws, the absence of relevant
boundary steady states, the fact that the six vectors $e_p+e_m$ generate the
flux cone and are extreme, the expansion \eqref{eq:q} of the determinant, the
separating hyperplane, the closure property, and $\Om(\N)\ne\emptyset$. The
twelfth is \texttt{N5\_not\_contractible}: $\Om(\N)$, with the subspace
topology, is not a \texttt{ContractibleSpace}. The file
\texttt{Solution.lean} proves all twelve along the lines of
Section~\ref{sec:example}, using only the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

Three things in this note lie outside Lean. Theorem~\ref{th:TF} is cited
from~\cite{TF23}; it is the only source of the path connectedness of
$\Om(\N)$. Remark~\ref{rem:hulls} is read off from \eqref{eq:q}. Panel~(c) of
Figure~\ref{fig} is a numerical illustration and is not used in any proof.

\subsection*{Acknowledgements}
This note answers a question posed by M\'at\'e L.~Telek and Elisenda Feliu
in~\cite{TF23}; the construction relies throughout on the framework developed
in \cite{FT22,T24,TF23}. The Lean formalisation and parts of the search for
the example were carried out with the assistance of AI systems; the author is
responsible for the mathematical content.

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\end{document}